\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tikz}
\usepackage[textwidth=158mm,textheight=239mm,centering,footskip=11mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{fancyhdr,enumitem}
\definecolor{ink}{HTML}{133956}
\definecolor{teal}{HTML}{046865}
\definecolor{rust}{HTML}{9B4126}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Admissible Euclidean tensor prices imply the approximate planar crossing bound},pdfauthor={OpenAI Codex (GPT-6.3 Astra, Ultra)},pdfsubject={Rational spans of integral tensors close to Boolean tensor networks},pdfkeywords={arithmetic tensor geometry, approximate planar crossing, Bohr sets, tensor networks, admissible prices}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[font=small,labelfont=bf]{caption}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\dist}{dist}
\newcommand{\credit}{\par\medskip{\normalfont\normalsize OpenAI Codex (GPT-6.3 Astra, Ultra)\par}
{\normalfont\small Generated under the coordination of Floris Alderliefste\par}
{\normalfont\footnotesize Full human review and understanding of the new arguments remain unconfirmed.\par}
\smallskip{\normalfont\small 1 January 2027\par}}
\begin{document}
\thispagestyle{plain}
\begin{center}\color{ink}\LARGE\bfseries Admissible Euclidean tensor prices imply the\\[2pt] approximate planar crossing bound\credit\end{center}

\begin{abstract}
We derive the approximate planar crossing bound asked about by Eto from OpenAI's recent existence theorem for Euclidean tensor prices satisfying the short-residue test. For all sufficiently large $N=2^k$, with network slack and family exponent both $1/100$, the crossing lies outside the rational span of integral arrays within entrywise error $N^{-1.3}$ of the real network span. Liu proved exclusion at $N^{-1040}$ using a two-error inequality. We also obtain exclusion at every fixed Frobenius radius below one and integer separating tests with coefficients bounded by $N^{1.3}$.
\end{abstract}

\section{How accurately must the networks agree?}
Two independent messages cross when the opposite vertices of a square receive equal labels. For $x=(x_0,x_1,x_2,x_3)\in[N]^4$, where $[N]=\{1,\ldots,N\}$, write
\[
 X_N(x)=\mathbf 1_{x_0=x_2}\mathbf 1_{x_1=x_3}.
\]
Suppose a collection of networks sends nearly all its information along the sides. Can one recover $X_N$ by first approximating integer arrays with the networks, then taking arbitrary rational linear combinations of those integer arrays?

This is the approximation problem in the anonymous formal work \cite{gln}, stated in mathematical terms by Eto \cite[\S6.2, Theorem 6.1]{Eto}. Number the vertices cyclically. Give each of the six edges $ij$ a label $y_{ij}=y_{ji}$ in a finite alphabet of size $d_{ij}$. A network outputs
\[
 F(x)=\sum_{y}\prod_{i=0}^3 A_i\big(x_i,(y_{ij})_{j\ne i}\big),
 \qquad A_i\in\{0,1\}\ \text{entrywise}.
\]
Call this array $\delta$-thin if it has such a presentation with, for some $\theta\in[0,1]$,
\begin{equation}\label{sizes}
 d_{01},d_{23}\le N^{\theta+\delta},\quad
 d_{12},d_{30}\le N^{1-\theta+\delta},\quad
 d_{02},d_{13}\le N^\delta .
\end{equation}
The split $\theta$ may change with the array. For a family $\F$ of at most $N^\delta$ thin arrays set $L=\spn_{\R}\F$ and
\[
 V_p(\eps)=\spn_{\Q}\{Y\in\Z^{N^4}:\dist_p(Y,L)\le\eps\}.
\]
We use the maximum entry norm for $p=\infty$ and the unnormalized Frobenius norm for $p=2$. The original assertion is that some $\delta>0$ and $B\in\R$ give $X_N\notin V_\infty(N^{-B})$ for every such family at infinitely many exponents $k$. See also the exposition in \cite[Theorem 3.26]{Guide}.

In a comparison continuing \cite{EtoOld}, Eto proved exact separation by comparing the wire lengths and asked whether the admissibility test in \cite[Definition 2.1]{ATC} also gives the approximate assertion. A difficulty is that errors can be multiplied by arbitrarily large rational coefficients. Our argument keeps the integral generators separate until the arithmetic estimate has been applied. This gives a bound for one packed array, independent of the final coefficients.

\begin{thm}\label{main}
Assume the price laws and short-residue test of Section~\ref{price}. Put
\[
 \delta_*=\frac{\sqrt2-1}{3+\sqrt2},\qquad
 u_0=\delta+\sqrt{8\delta(1+\delta)},\qquad
 B_0=1+u_0+\delta/2.
\]
Let $0<\delta<\delta_*$. For all sufficiently large $N=2^k$, uniformly over the families above, the following conclusions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item\label{max} For any fixed $B>B_0$ one has $X_N\notin V_\infty(N^{-B})$.
\item\label{eu} If $\delta<(\sqrt{10}-3)/2$, then $X_N\notin V_2(1-N^{-\sigma})$ for $0<\sigma<2-u_0+2\delta$. In particular every fixed radius below one works.
\item\label{test} For any fixed $B>B_0$ there is $g\in\Z^{N^4}$ such that
\[
 \norm{g}_\infty\le N^B,\quad \langle g,F\rangle=0\ (F\in\F),\quad
 \langle g,X_N\rangle\ne0 .
\]
\end{enumerate}
\end{thm}
The existence of a price satisfying these hypotheses is the input from OpenAI's preprint \cite[Theorem 2.2]{ATC}. The implication itself needs only four sites at a time. At $\delta=1/100$ we have $B_0=1.015+\sqrt{0.0808}<1.3$. The two multisets with multiplicities $g^+$ and $g^-$ in \ref{test} give equal totals for every network and different crossing counts. This is the form of separation used by Zhuang \cite[\S5.2, Theorem 21]{Zhuang} for signed side tables. Here the two diagonals can carry additional labels. In the other direction we construct families admitting approximation when $B<1/2+2\delta$ in Section~\ref{examples}.

\paragraph{Earlier proofs.}
Liu \cite[\S17.2, Proposition 17.1]{Liu}, also \cite[pp.~82--83]{LiuShort}, already proves the all-large-$k$ conclusion for $\delta=1/100$, $B=1040$. He represents $2^{-1024k}X_N$ by at most $N^4$ integral generators, takes fractional parts of the coefficients and restores the scale. This produces an error divisible by $2^{1024k}$ and a small real error. He applies the planar comparison from \cite[Theorem 1.1]{ATG}. The change of tolerance here uses a different arithmetic input and a different way of handling the generators.

Nelson's workbook \cite[Chapter RCC 24, \S3]{Nelson} derives the qualitative assertion from Zhuang's integer separation and gives a converse. A direct formal comparison with the dyadic obstruction of Alp\"oge, Anonymous and Claude \cite{AAC} is due to the Serious Integers project \cite{SI}. We give that comparison in Section~\ref{cycles} to specify exactly what is being separated. Washburn's earlier equivalence \cite[pp.~2--6]{Wash}, also \cite[Appendix A]{Drum}, concerns two dyadic formulations.

\section{One congruence for a whole list}\label{price}
We spell out the part of \cite[\S\S2.1--2.2]{ATC} used below. At four distinct sites of Euclidean space consider a spectral point $\phi$ on rational tensors of arbitrary finite leg dimensions, in the sense of Strassen \cite{Strassen}. It is nonnegative, sends zero and the scalar unit to zero and one, multiplies on tensor products grouped by site, adds on direct sums taken at all sites, and is nonincreasing under separate rational linear maps at the sites. Thus $\phi$ is invariant under nonzero rational scaling and subadditive under ordinary sums, by folding each leg of the direct sum.

Let $w=\sqrt{2\pi}\,\mathbb E\max_i\langle G,z_i\rangle$ for a standard Gaussian $G$ on the span of the sites $z_i$. In the plane this gives the mean width diversity of Bryant and Tupper \cite[Example 10]{BT}, with a segment assigned its length. The price $w\log\phi$ of a wire
$\sum_{\ell=1}^d e_\ell\otimes e_\ell$ between $z_i,z_j$, padded by units elsewhere, is $|z_i-z_j|\log d$. For the related cost of a common label at three sites see Feng \cite{Feng}. Here the constraint concerns closeness to integral arrays, distinct from sign constraints on a Walsh--Hadamard tensor at four sites \cite{Shiro}. The arithmetic assumption is that for an integral array $D$ and its entrywise centered residue $R_aD$ modulo $2^a$,
\begin{equation}\label{res}
 a\in\Z,\quad a\ge2,\quad 0<\norm{R_aD}_2<2^{a-1}
 \quad\Longrightarrow\quad \phi(R_aD)\le4a\,\phi(D).
\end{equation}
The strict norm bound precludes ties. Rodgers \cite[Theorem 2.2]{Rod} gives the underlying fixed-prime test. The next step uses the small-error congruence of Nilsson \cite[\S4]{Nil} and Eto \cite[Proposition 3.5]{Eto}.

\begin{lem}\label{pack}
Let $Y_i$ be integral arrays of one format, $1\le i\le r$. Let $F_j$ be integral arrays of this format. If $b_{ij}\in 2^{-a}\Z$, $a\ge2$, and
\[
 \sum_i\big\|Y_i-\textstyle\sum_j b_{ij}F_j\big\|_2^2<1/4,
\]
every $X\in\spn_\Q\{Y_i\}$ satisfies $\phi(X)\le(1+4a)\sum_j\phi(F_j)$.
\end{lem}
\begin{proof}
Enlarge the first leg by a factor $\Q^r$. In that leg place the new indices in
\[
 Y=\sum_i e_i\otimes Y_i,\qquad A=\sum_j (b_{ij})_{i=1}^r\otimes F_j .
\]
A linear form on the new factor extracts $X$ from $Y$. Adjoining the vector in the $j$th summand of $A$ is itself a local linear map. Hence $\phi(X)\le\phi(Y)$ and $\phi(A)\le\sum_j\phi(F_j)$. The integral tensor $2^a(Y-A)$ has norm below $2^{a-1}$, so it is exactly $R_a(-2^a A)$. By \eqref{res} and scaling, $\phi(Y-A)\le4a\phi(A)$, also if $Y=A$. Add the two bounds.
\end{proof}

\begin{lem}\label{rank}
Write $m=\dim L$ and $r=\dim_\Q V_p(\eps)$. If $p=\infty$, $\eps=N^{-B}$ and $B>\delta/2$, then $r=O_{B,\delta}(m)$. For $p=2$ and $0<\eps<1$,
\[
 (r-m)\log(1/\eps)\le m(4+6\delta)\log N.
\]
\end{lem}
\begin{proof}
If $m=0$ the conclusions follow by integrality. Begin a basis of $V_p$ with $m$ independent members of $\F$ and complete it from the defining generators. Every network entry has size at most $N^{2+6\delta}$ by counting its internal labels. For each $m<h\le r$ take a nonzero minor of the first $h$ rows with $h$ columns. Subtract an approximating real linear combination of the initial $m$ rows from each later row. The original determinant is a nonzero integer, so Hadamard's inequality gives
\[
 1\le(\sqrt h\,N^{2+6\delta})^m
 \begin{cases}
  (\sqrt h\,\eps)^{h-m}&p=\infty,\\
  \eps^{h-m}&p=2 .
 \end{cases}
\]
In the first case try $h=Cm$ with an integer $C$ such that $(C-1)(B-\delta/2)>2+13\delta/2$. As $m\le N^\delta$, the right side tends to zero if such a prefix exists along an unbounded sequence. In the second case use $h=r\le N^4$, with nothing to prove if $r=m$.
\end{proof}

\section{Restriction to a rectangle of labels}\label{geometry}
Keep all labels at sites $0,2$ and the same $Q=\lfloor N^u\rfloor$ labels at sites $1,3$, for some $u_0<u<1$. Write a prime for this restriction. Take the four sites in order to be $(c,0),(0,s),(-c,0),(0,-s)$, with $(c,s)$ the unit vector in the direction $(1-\delta,u-\delta)$. The hull is a translate of a sum of two unit segments, so $w=2$ by additivity of support functions. Thus
\begin{equation}\label{pair}
 \phi(X_N')=N^c Q^s,\qquad
 \phi(F_j')\le N^{1+(2+c+s)\delta}.
\end{equation}
Indeed, each contracted network is a local image of the product of its six wires. The four sides have length one and their logarithmic alphabet sizes sum to at most $(2+4\delta)\log N$. Each diagonal has at most $N^\delta$ labels.

Take any $h\le r$ of the integral basis rows in Lemma~\ref{rank}. For each, fit a real approximant in the initial $m$ rows and restrict. If the combined Frobenius norm of the restricted errors is $o(1)$, round every coefficient to the nearest multiple of $2^{-10k}$. The additional norm is at most
\[
 \sqrt h\,NQ\,mN^{2+6\delta}N^{-10}\le N^{-4+7\delta}.
\]
It follows from Lemma~\ref{pack} that any rational combination $T$ of these restricted rows satisfies
\begin{equation}\label{cost}
 \phi(T)\le(1+40k)N^{1+(3+c+s)\delta}=o(N^c Q^s).
\end{equation}
The strict exponent gap is
\[
 c(1-\delta)+s(u-\delta)-(1+3\delta)
 =\sqrt{(1-\delta)^2+(u-\delta)^2}-(1+3\delta)>0
\]
by the choice of $u$. This is where the angle of the rhombus matters.

\begin{proof}[Proof of Theorem~\ref{main}\,\ref{max}]
Choose $u$ so close to $u_0$ that $B>1+u+\delta/2$, possible since $\delta<\delta_*$ gives $u_0<1$. Use all $r$ rows. The combined norm is at most $\sqrt r\,NQ N^{-B}=o(1)$ by Lemma~\ref{rank}. If $X_N$ belonged to their rational span, \eqref{cost} would apply to $X_N'$, contradicting \eqref{pair}.
\end{proof}

\paragraph{Choice of geometry.}
One can check how much of this threshold comes from the particular estimate. Allow label exponents $v,u\in[0,1]$ and arbitrary Euclidean positions $m_1\pm x,m_2\pm y$ on the two diagonals. Put $a=|x|$, $b=|y|$ and let $U\ge V$ be $|x+y|,|x-y|$ in decreasing order. The opposite-side sums dominate $2U,2V$ in the corresponding order by the triangle inequality. Also $w\ge U+V$. Indeed, center the midpoints about zero, reflect all positions in zero and exchange the endpoints of both diagonals. This preserves $w$. Averaging with the original positions can only decrease $w$ by convexity. The resulting parallelogram has width $U+V$.

In units of $\log N$, using the worst split $\theta$ in \eqref{sizes} and allowing $N^\delta$ summands costs at least
\[
 2U+3\delta(U+V)\ge 2(1+3\delta)\sqrt{a^2+b^2}
\]
for the sides and the sum alone. For the last inequality use $2(a^2+b^2)=U^2+V^2$. The ratio of the two sides as a function of $V/U$ has its minimum at an endpoint, and the smaller endpoint value is one at $V/U=1$ in our range of $\delta$. After charging for the diagonal labels, a strict gap requires
\[
 (v-\delta)a+(u-\delta)b>(1+3\delta)\sqrt{a^2+b^2}.
\]
Both exponents must exceed $\delta$. Cauchy--Schwarz gives precisely the condition attained by the aligned rhombus. At fixed $v+u$, the squared length of $(v-\delta,u-\delta)$ is largest at the ends of the segment in $[\delta,1]^2$. Thus the infimum of $v+u$ for a strict gap is $1+u_0$. This optimizes only the placement and label sizes in this estimate.

\section{Frobenius errors close to one}
For a uniformly random $Q$-subset of the labels, any given entry survives with probability at most $Q/N$, including when its two labels agree. For a fixed radius below one, the expected squared norm of all restricted errors is therefore $O(mk Q/N)$ by Lemma~\ref{rank}. This tends to zero if $u_0<u<1-\delta$. To allow the radius to tend to one much faster, we separate out some coordinates.

\begin{lem}\label{minors}
Let $A$ be the $r$ by $N^4$ matrix of basis rows in Lemma~\ref{rank} for $p=2$, $\eps\le1$. For any set $J$ of $r$ independent columns, the columns outside $J$ have rank $h\le(8+12\delta)mk$.
\end{lem}
\begin{proof}
Subtract approximants as in Lemma~\ref{rank}. This preserves every maximal minor. By Cauchy--Binet and Hadamard, the sum of their squares is at most $(N^{4+6\delta})^{2m}$. Each nonzero minor contributes at least one. Choose $h$ independent columns outside $J$. Every subset of these can be completed to a basis using only columns in $J$, giving at least $2^h$ different nonzero minors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\,\ref{eu}]
Choose $u>u_0$ sufficiently close to $u_0$ so that $u+\delta<1$ and
$\delta+\sigma+u-1<c+su$. Indeed $c+su>1+(3+c+s)\delta$ by the strict gap. The condition $u_0+\delta<1$ is equivalent to the restriction on $\delta$ in \ref{eu}. Lemma~\ref{rank} gives $r=O(mk N^\sigma)$.

Suppose $X_N$ is in the row span over $\Q$. Choose $h$ rows spanning the restriction outside $J$. Write $X_N=T_0+E$, where $T_0$ is a rational combination of these rows, and $E$ is supported on $J$. There is a restriction for which the squared norm of their combined errors is at most $3hQ/N$ and $|\operatorname{supp}E'|\le3rQ/N$, by expectation and Markov's inequality. A quantity of zero expectation here vanishes. The first bound is $o(1)$, so \eqref{cost} applies to $T_0'$. Each nonzero coordinate costs at most one unit of $\phi$ on its own. Hence
\[
 \phi(X_N')\le\phi(T_0')+3rQ/N=o(N^c Q^s),
\]
a contradiction. The same proof allows every $\sigma<2-u_0+(2+c_0+s_0)\delta$, where $(c_0,s_0)$ is the limiting direction at $u=u_0$.
\end{proof}

At radius one all coordinate vectors already qualify for $L=0$. Even at $\sqrt{1-N^{-4}}$ they all qualify if $L$ is spanned by the constant array of ones, which is thin. Thus the fixed-radius statement is sharp, and the rate of approach matters.

One can also put $X_N$ in the span at radius $1-N^{-\sigma}$ for $\sigma>3-6\delta$. Here are details in the range of Theorem~\ref{main}. Put $m=\lfloor N^\delta\rfloor$, $a=\lfloor N^{1/4+\delta/2}\rfloor$, $p=a^2m$. Partition $[N]$ as evenly as possible into $mp$ classes labelled $(i,j)\in[m]\times[p]$ for the first diagonal, and into $p$ classes labelled $\ell$ for the second. Let $F_i$ require both first-diagonal labels to belong to group $i$ and agree in $j$, and the other pair to agree in $\ell$. Each class index in $[p]$ consists of two $[a]$ digits and one $[m]$ digit. Send the first two along the two paths of length two between the endpoints, enforcing equality at the intermediate vertices. Compare the third along the diagonal. Each side carries two $[a]$ digits. This gives a unique internal assignment on acceptance and satisfies \eqref{sizes} with $\theta=1/2$. Now $|\operatorname{supp}F_i|\le p^2(2N/(mp))^2(2N/p)^2$. Each unit vector on the crossing projects onto one such $F_i$ with squared projection norm at least $m^2p^2/(16N^4)\gg N^{-3+6\delta}$. Thus these unit vectors all qualify and sum to $X_N$.

\section{An integer test with small coefficients}
We use the Gaussian method of Banaszczyk \cite[Lemma 2.4 and Theorem 3.2]{Ban} and the subdivision in Liu \cite[Lemma 17.2]{Liu}. Scott \cite[Theorem 2.1 and Lemma 3.1]{Scott} already obtains logarithmic loss for $\norm X_\infty\le1$ by finite Fourier averaging. For $d<4^p$, if no separating test of height at most $(2p+1)m$ exists, he writes $X$ as a sum of $m$ integral vectors within $3/m$ of $L$. For the crossing take $p=2k+1$ and $m=\lceil 3/\eps\rceil$. The Gaussian argument below gives a uniform bound for all integral targets.

\begin{lem}\label{trans}
Let $L\subset\R^d$ be spanned by the columns of an integral matrix $F$ with $m$ columns. If $X\in\Z^d$ lies outside the rational span of integral points within maximum distance $\eps>0$ of $L$, there is $g\in\Z^d\cap L^\perp$ with
$\langle g,X\rangle\ne0$ and $\norm g_\infty\le 3\log(8d)/(\pi\eps)$.
\end{lem}
\begin{proof}
Put $H=3\log(8d)/(\pi\eps)$ and $\pi t^2 H^2=\log(8d)$. Suppose every such $g$ of norm at most $H$ kills $X$. Periodize a Gaussian and average it along $L$. By the Fourier series of the periodized Gaussian,
\[
 P(x)=\int_{[0,1]^m}\sum_{z\in\Z^d}e^{-\pi\norm{x-Fu-z}_2^2/t^2}\,du
 =t^d\sum_{g\in\Z^d\cap L^\perp}e^{-\pi t^2\norm g_2^2}e^{2\pi i\langle g,x\rangle}.
\]
Both representations converge absolutely, and $P(x)\le P(0)$. For any lattice, a Gaussian sum over its translate is at most the unshifted sum. Project the shift to its span and apply the same positive Fourier series there. Completing the square after multiplying by $e^{\pm 2\pi t^2 H g_i}$ therefore bounds the relative mass of $|g_i|>H$ in the frequency sum at zero by $2e^{-\pi t^2H^2}$. The full tail is at most $1/4$. The other frequencies have phase one at every $\lambda X$, so $P(\lambda X)\ge P(0)/2$.

In the integral put $y=x-Fu-z$. For $y_i>t^2H$, the summand is bounded by $e^{-\pi t^2H^2}$ times the Gaussian at $y-t^2H e_i$ by completing the square. Use the other shift for $y_i<-t^2H$. Since every shifted $P$ is bounded by $P(0)$, the part with $\norm y_\infty>t^2H$ contributes at most $P(0)/4$. Thus every $\lambda X$ lies within $t^2H=\eps/3$ of $L+\Z^d$. Subdivide the segment from zero to $X$ into steps of maximum norm at most $\eps/3$. Choose integral representatives modulo $L$ with those errors, using $0$ and $X$ at the endpoints. Successive differences are integral and within $\eps$ of $L$, and sum to $X$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\,\ref{test}]
Use \ref{max} at any $B'$ strictly between $B_0$ and $B$, then apply Lemma~\ref{trans} with $d=N^4$, $\eps=N^{-B'}$. The logarithmic factor is absorbed by $N^{B-B'}$.
\end{proof}

\section{Families that do approximate the crossing}\label{examples}
For comparison we need a way to share one label among all four vertices. The rate is suggested by the minimum cut in Vrana and Christandl \cite[Theorem 1]{VC}. We need Boolean masks with exact recovery. We specialize the hashing argument of Christandl, Vrana and Zuiddam \cite[Proposition 3.1.2 and \S3.3]{CVZ}, giving details for the unequal edges.

\begin{prop}\label{low}
For each fixed $\delta>0$ and $B<1/2+2\delta$, for all sufficiently large $k$ there is an allowed family for which $\dist_\infty(X_N,L)\le N^{-B}$. In particular $X_N$ itself is one of the integral generators.
\end{prop}
\begin{proof}
Use side sizes $q=\lfloor N^{1/2+\delta}\rfloor$ and diagonal sizes $d=\lfloor N^\delta\rfloor$. Each vertex sees $K=q^2d$ triples. There are $K^2$ full assignments. We first impose four local conditions leaving $R=K^{1-o(1)}$ full assignments, each determined by any one of its local triples.

Take an integer $p\in[100\sqrt K,100\sqrt K+3]$ prime to three. Choose $D\subset[0,p/4)\cap\Z$ of size $p^{1-o(1)}$ such that $d_0+d_1+d_2=3d_3$ modulo $p$ in $D$ forces equality. Indeed take $\ell=\lfloor\sqrt{\log p}\rfloor$ digits in base $3a$ with $a=\lfloor(p/4)^{1/\ell}/3\rfloor$, using digits from $0$ to $a-1$. Some sphere about zero contains at least $a^\ell/(1+\ell a^2)=p^{1-o(1)}$ digit vectors. There is no wraparound or carry in the equation and strict convexity gives the assertion.

Orient the edges and assign independent uniform elements of $\Z/p\Z$ to all pairs of an edge and its label. Write $s_i$ for the incoming sum minus the outgoing sum at $i$. Require $s_0,s_1,s_2,-s_3/3$ to belong to $D$, one test at each vertex. Since the sums add to zero these four values coincide. For any assignment, $(s_0,s_1,s_2)$ is uniform, since tree edges solve the three equations uniquely once the other edges are fixed. The expected number passing is $K^2|D|/p^3$.

Condition on all six random values of one passing assignment. A different passing assignment sharing a triple has the same common value. Its changed edges lie on the other three vertices and the new values on them are independent. If one edge changes, its value is prescribed. If two edges or the whole triangle change, the two independent sum conditions have probability $p^{-2}$, by solving on a tree again. A union bound over the shared vertex and changed edges gives probability at most
\[
 4(3q/p+3q^2/p^2+K/p^2)<1/2
\]
of any collision. Thus some choice gives at least $K^2|D|/(2p^3)$ isolated assignments. Retain at each vertex only triples they use. Each surviving assignment passed the old tests and shares a triple with an isolated one, hence equals it. This proves the claimed size, since $R\le K$.

Each accepted triple now identifies an index $i\in[R]$. Choose independent random sign functions $f_i,g_i$ on $[N]$, with all values independent. Use $f_i$ at vertices $0,2$ and $g_i$ at $1,3$, evaluated at the visible label, and zero on rejected triples. Each signed table is a difference of two Boolean tables. Multilinearity puts this sum of $R$ products in the span of at most 16 thin arrays. Repeat in $\lfloor N^\delta/16\rfloor$ independent batches. For $T=R\lfloor N^\delta/16\rfloor=N^{1+4\delta-o(1)}$, the allowed span contains
\[
 A(x)=T^{-1}\sum_{i=1}^{T} f_i(x_0)g_i(x_1)f_i(x_2)g_i(x_3).
\]
On the crossing $A=1$. Elsewhere each entry is an average of independent uniform signs. Since $\cosh z\le e^{z^2/2}$, the probability of absolute error above $t$ at any fixed entry is at most $2e^{-Tt^2/2}$. With $t=\sqrt{12\log N/T}$, summing over the entries gives probability at most $2/N^2$. This proves the bound.
\end{proof}

For this construction flatten $A$ along $01\mid23$. It is a Gram matrix of $N^2$ unit vectors of rank at most $T$. Comparing squared trace with $T$ times the sum of squared entries gives $t^2\ge(N^2-T)/(T(N^2-1))$ for the maximum off-diagonal magnitude. This limits the method when $\delta<\delta_*$, since we can use at most $K$ distinct triples per batch. Compare the trace estimate in \cite[Lemma 2.2]{Alon}. A general thin array need not have this rank bound.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=112cm,y=2cm,font=\small]
\def\dd{0.09383632}
\fill[teal!10] (0,2.4) -- plot[domain=0:1,samples=101,variable=\t] ({\dd*\t*\t},{1+1.5*\dd*\t*\t+sqrt(8*\dd*\t*\t*(1+\dd*\t*\t))}) -- (\dd,2.4) -- cycle;
\fill[rust!10] (0,0) -- (0,.5) -- (\dd,{.5+2*\dd}) -- (\dd,0) -- cycle;
\foreach \y in {0.5,1,1.5,2} {\draw[black!14] (0,\y) -- (\dd,\y);\draw (0,\y) -- ++(-2pt,0) node[left] {$\y$};}
\draw[teal,thick] plot[domain=0:1,samples=101,variable=\t] ({\dd*\t*\t},{1+1.5*\dd*\t*\t+sqrt(8*\dd*\t*\t*(1+\dd*\t*\t))});
\draw[rust,thick] (0,.5)--(\dd,{.5+2*\dd});
\draw[densely dashed,black!55] (\dd,0)--(\dd,2.4);
\draw[->] (0,0)--(.100,0) node[right] {$\delta$};
\draw[->] (0,0)--(0,2.55) node[above] {$B$};
\foreach \x/\lab in {0/0,.02/0.02,.04/0.04,.06/0.06,.08/0.08,\dd/\delta_*} {\draw (\x,0)--++(0,-2pt) node[below] {$\lab$};}
\node[teal] at (.032,2.17) {Exclusion for every family};
\node[rust] at (.047,.28) {An approximating family exists};
\node[ink] at (.056,1.12) {Undecided by these estimates};
\node[teal,fill=white,inner sep=1pt] at (.057,1.776) {$B_0$};
\node[rust,fill=white,inner sep=1pt] at (.018,.53) {$1/2+2\delta$};
\end{tikzpicture}
\caption{Entrywise tolerance $N^{-B}$ for $0<\delta<\delta_*$. Theorem~\ref{main}\,\ref{max} applies above the curved boundary and Proposition~\ref{low} below the line. Both inequalities are strict. At $\delta=0.01$ the two cutoffs are approximately $1.2993$ and $0.52$.}
\end{figure}

\section{What the dyadic statement says}\label{cycles}
We finish by writing out the comparison of the two formal statements. Both implications occur in the Lean work of Serious Integers \cite{SI}. The rounding and subdivision also occur in the anonymous library \cite{gln}. The proof here accounts for the parameters directly.

A signed cycle has vertex entries in $\{-1,0,1\}$, trivial diagonals and alternating side sizes $2^p,2^{k-p}$, $0\le p\le k$ integral. The dyadic assertion of Alp\"oge, Anonymous and Claude \cite{AAC} says that there are $\eta>0$ and an integer $C\ge0$ such that for infinitely many $k$ there is no solution to
\begin{equation}\label{dcl}
 \norm{X_N/M-U-Z}_\infty\le M^{-2},\qquad
 M=N^C,\quad U=\sum_{j=1}^J 2^{-h_j} S_j ,
\end{equation}
where $Z$ is integral, $J\le N^\eta$, $h_j$ are nonnegative integers and $S_j$ are signed cycles, with $p$ allowed to vary.

\begin{prop}[Serious Integers \cite{SI}]
The dyadic assertion is equivalent to the original infinitely-many-$k$ assertion of Section~1.
\end{prop}
\begin{proof}
Given $\delta,B$ in Section~1, take $\eta=\delta/2$, $C>\max(B,0)$ integral. Split every signed table into a difference of Boolean ones. A solution to \eqref{dcl} would place $U$ in the real span of at most $16J\le N^\delta$ thin arrays for large $k$, using $\theta=p/k$. But $Z$ and $X_N-MZ$ are integral and within $M^{-1}+M^{-2}$ and $M^{-1}$ of $-U$ and $MU$, respectively. Both qualify as generators, and adding $M$ times the first to the second gives $X_N$.

Conversely, fix $\eta,C$ and put $\delta=\min(\eta/10,1/14)$ and $B=2C+5$. Given membership, express $X_N/M$ using at most $N^4$ integral generators. Put integer parts of their coefficients into $Z$ and replace the remaining generators by their real approximants at total error at most $N^{4-B}$. For each thin array freeze both diagonal labels. Divide the sides into blocks of length $2^p$ or $2^{k-p}$ as appropriate, with $p=\lfloor\theta k\rfloor$. Pad the last blocks by zero. The first pair needs at most $3N^\delta$ blocks per side and the other at most $2N^\delta$. This gives at most $36N^{6\delta}$ Boolean cycles per array, hence $36N^{7\delta}$ in all. Their entries are at most $N^2$.

Put integer parts of the new coefficients into $Z$ again. Keep $h=(2C+4)k$ binary digits of each fraction. For large $k$ the total error and number of terms satisfy
\[
 N^{4-B}+36N^{7\delta+2}2^{-h}\le N^{-2C},\qquad
 36hN^{7\delta}\le N^\eta.
\]
Thus membership would give \eqref{dcl}. Each reduction preserves the excluded sizes after discarding a finite initial segment.
\end{proof}

The comparison identifies a common obstruction. It says nothing about extending a prescribed planar price to a compatible system on all Euclidean configurations. The Lean references identify the original statements and proofs. We have used source inspection without a new kernel replay.


\small
\begin{thebibliography}{99}
\bibitem{AAC} L. Alp\"oge, Anonymous and Claude, arithmetic Lean release, December 2026, project on zeros of $L$-functions, M32970 and M91195. A. V. Sutherland's edition, project 14, revision d4095ece, \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/d4095ece07abc1a29b3b774a14932f72dc158b13/projects/14-l-function-zeros/src/P/Framework/TensorValuations/DyadicCycleApproximation/DyadicFourCycleTable.lean#L11-L30}{dyadic tables, lines 11--30} and \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/d4095ece07abc1a29b3b774a14932f72dc158b13/projects/14-l-function-zeros/src/P/Framework/TensorValuations/DyadicCycleApproximation/DyadicCycleLowerBound.lean#L9-L11}{lower bound, lines 9--11}.
\bibitem{Alon} N. Alon, \href{https://web.stanford.edu/class/cs114/readings/JL-Alon.pdf}{Perturbed identity matrices have high rank}, Combin. Probab. Comput. 18 (2009), 3--15.
\bibitem{gln} Anonymous, \texttt{constantterm/gln}, Lean sources, revision 9924a353, PlanarCrossing. See the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/Defs.lean#L11-L39}{definitions}, \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/Main.lean#L17-L20}{Seed theorem}, \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/ApproximateSpans.lean#L91-L105}{rounding lemma} and \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/Trees/CrossingHypothesis.lean#L15-L140}{cycle subdivision}.
\bibitem{Ban} W. Banaszczyk, \href{https://doi.org/10.1007/BF02574039}{Inequalities for convex bodies and polar reciprocal lattices in $\R^n$}, Discrete Comput. Geom. 13 (1995), 217--231.
\bibitem{BT} D. Bryant and P. Tupper, \href{https://doi.org/10.46298/dmtcs.2080}{Diversities and the geometry of hypergraphs}, Discrete Math. Theor. Comput. Sci., Example 10.
\bibitem{CVZ} M. Christandl, P. Vrana and J. Zuiddam, \href{https://arxiv.org/abs/1609.07476v2}{Asymptotic tensor rank of graph tensors: beyond matrix multiplication}, \href{https://arxiv.org/abs/1609.07476v2}{arXiv:1609.07476v2}, \S3.
\bibitem{Guide} Claude Fable 5.2, Codex Astra 6.3 and Gemini Neon, at the request of M. O. Rubinstein, \href{https://hexagonmath.org/pdf/2701.00220v1#page=47}{The proofs in \texttt{constantterm/gln}}, Hexagon 2701.00220v1, Theorem 3.26.
\bibitem{EtoOld} T. Eto, \href{https://hexagonmath.org/2612.04265v4}{The integers we thought we knew}, Hexagon 2612.04265v4, \S\S4--5 and Appendix F. With Claude Fable 5.2, Opus 5.5 and checks by Codex.
\bibitem{Eto} T. Eto, \href{https://hexagonmath.org/pdf/2701.00281v1#page=23}{Understanding the Grand Riemann Hypothesis: an introduction to arithmetic tensor curves}, Hexagon 2701.00281v1, pp.~23--24. Drafting by Claude Opus 5.6 and checks by Codex.
\bibitem{Feng} P. Feng, \href{https://arxiv.org/abs/2612.21913}{Arithmetic tensor geometry and the cost of sharing information}, \href{https://arxiv.org/abs/2612.21913}{arXiv:2612.21913}, opening example. Analysis and verification with GPT-6.3 Astra Ultra, and AI contributions to writing.
\bibitem{Shiro} R. Shiroshita, \href{https://doi.org/10.5281/zenodo.25727412}{Breaking Amano's barrier, universal determinant-entropy obstructions, and improved spectral-price lower bounds for Walsh--Hadamard four-corner tensors}, Zenodo 25727412.
\bibitem{Liu} B. Liu, \href{https://hexagonmath.org/pdf/2612.13317v2#page=86}{The Riemann zeta function and Hecke characters}, Hexagon 2612.13317v2, \S17. The author credits strategies of \texttt{constantterm} and work by Codex and Claude in this and the following paper.
\bibitem{LiuShort} B. Liu, \href{https://hexagonmath.org/pdf/2612.13313v2#page=82}{The Riemann zeta function and Hecke characters via OpenAI's arithmetic tensor geometry}, Hexagon 2612.13313v2, Proposition 17.1.
\bibitem{Nelson} P. D. Nelson (compiler), \emph{GRH and more via exercises}, AI-drafted workbook, \href{https://github.com/ultronozm/grh-workbook/blob/9b776710a02916fe25dbfa3137fe6add0deaa915/20270211T130000--from-side-tables-to-the-crossing-obstruction__workbook.tex#L174-L345}{From side tables to the crossing obstruction}, revision 9b776710, Theorem 24.3.1 and remark.
\bibitem{ATG} OpenAI, \href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex#L217-L273}{Arithmetic tensor geometry}, 11 December 2026, Theorem 1.1.
\bibitem{ATC} OpenAI, \href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/I/paper.tex#L1052-L1177}{The arithmetic tensor curve and the zeros of Euler products}, I, 30 December 2026, \S2, Definition 2.1 and Theorem 2.2.
\bibitem{Rod} J. Rodgers, \href{https://doi.org/10.5281/zenodo.25228539}{A fixed-prime criterion for adelic tensor comparison}, \S2, Zenodo 25228539. The author describes extensive AI use in research and writing.
\bibitem{Nil} W. Nilsson, \href{https://certxiv.org/pdf/certxiv:2612.00158v2.pdf}{One precision rate for arithmetic tensor comparison}, CertXiv 2612.00158v2. Comparison and formal proofs by ChatGPT (GPT-6.3 Astra), further work and writing by Codex under Nilsson's direction.
\bibitem{Scott} N. Scott, \href{https://hexagonmath.org/pdf/2612.13504v1#page=9}{Studies in arithmetic tensor prices, Frobenius distributions and complex power towers}, Hexagon 2612.13504v1, Part I, pp.~9--12. Mathematical development and writing with OpenAI Codex.
\bibitem{Strassen} V. Strassen, \href{https://doi.org/10.1515/crll.1988.384.102}{The asymptotic spectrum of tensors}, J. reine angew. Math. 384 (1988), 102--152.
\bibitem{SI} Serious Integers contributors (artuskg), \href{https://github.com/artuskg/serious-integers-public/blob/5c1c3d48a56331732443b0eb27ca0538336f3c77/bridges/2026-12-31-four-lean-bridges/README.md#L1-L40}{Four cross-library Lean bridges}, 31 December 2026, revision 5c1c3d48. AI-produced Lean proofs, \href{https://github.com/artuskg/serious-integers-public/blob/5c1c3d48a56331732443b0eb27ca0538336f3c77/bridges/2026-12-31-four-lean-bridges/gln-to-alp12/core/Proof.lean#L112-L225}{\texttt{gln-to-alp12}, lines 112--225}, and \href{https://github.com/artuskg/serious-integers-public/blob/5c1c3d48a56331732443b0eb27ca0538336f3c77/bridges/2026-12-31-four-lean-bridges/alp12-to-gln/core/Proof.lean#L153-L456}{\texttt{alp12-to-gln}, lines 153--456}.
\bibitem{VC} P. Vrana and M. Christandl, \href{https://arxiv.org/abs/1603.03964}{Entanglement distillation from Greenberger--Horne--Zeilinger shares}, \href{https://arxiv.org/abs/1603.03964}{arXiv:1603.03964}, Theorem 1.
\bibitem{Wash} J. Washburn, \href{https://doi.org/10.67347/pith.preprint.2026.000119}{One obstruction under two proofs: what the OpenAI and Alp\"oge formal libraries share}, 16 December 2026.
\bibitem{Drum} J. Washburn, \href{https://doi.org/10.5281/zenodo.25389785}{The prime drum: reflection Krein geometry, finite prime-ledger cavities, spectral prime rigidity, and the planar crossing wall}, Zenodo 25389785, Appendix A.
\bibitem{Zhuang} S. Zhuang, \href{https://hexagonmath.org/2612.04488v2}{A constructive bound for weighted prime sums in the tensor proof of the Riemann hypothesis}, Hexagon 2612.04488v2, \href{https://github.com/suquark/understanding-rh/blob/72c2dc697f14dfe27c7b143597ef5023dd65a527/paper/source/four-gap.tex#L50-L123}{\S5.2, Theorem 21}. Development, formal proofs and writing with OpenAI Codex.
\end{thebibliography}
\end{document}